\documentclass[11pt]{amsart}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The hypercube sieve for systems of congruences},
 pdfauthor={Nathan M. Nichols},
 pdfsubject={Interval densities for unions of residue classes with bounded moduli}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\RZ}{\mathbb R/\Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\wh}{\widehat}
\newcommand{\ee}{\mathrm e}
\newcommand{\lcm}{\operatorname{lcm}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\bstar}{\beta_*}
\newcommand{\Norm}[1]{\left\|#1\right\|}
\title[The hypercube sieve]{The hypercube sieve for systems of congruences}
\author{Nathan M. Nichols}
\thanks{Manuscript and original figures under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Accompanying software under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.}
\date{28 December 2026}
\begin{document}
\begin{abstract}
Let $p$ be the periodic density of a union of residue classes with
moduli at most $Y$, and let $p_I$ be its density on any interval of
$X$ consecutive integers, where $2\le Y\le X$. Put
$\rho=\log X/\log Y$. We prove $|p_I-p|\ll p\exp(-0.148\rho)$ for
$\rho\ge C(1+\log(1+\log Y))^2$, uniformly in the number of classes
and the overlaps among them. A constant threshold suffices if the
sets of prime-power divisors of the moduli have bounded VC dimension.
This includes moduli with a bounded number of distinct prime factors.

Order the classes and assign each a vector of norm at most one.
Label each integer by the vector of the first class containing it,
or by zero if it belongs to none. A weighted count on a Boolean
cube bounds the sum of squared Fourier coefficients of this label
at large denominators. We then compare the union indicator in mean
square with a sum of functions smoothed along the individual
progressions.

The worst absolute error is $O_A(Y^{-A})$ for every fixed $A>0$
exactly when $\log Y=o(\sqrt{\log X})$. For moduli with a bounded
number of distinct prime factors the worst error tends to zero
exactly when $Y=X^{o(1)}$. For unrestricted moduli, we prove that
the worst error tends to zero for all $Y=X^{o(1)}$ if and only
if it stays bounded away from one at some fixed power
$Y=X^\delta$, $0<\delta\le1$.
\end{abstract}
\maketitle
\section{The interval problem}\label{sec:intro}

Suppose one excludes the multiples of $6$ and the multiples of $10$.
The two exclusions overlap at the multiples of $30$, so the surviving
proportion is $1-1/6-1/10+1/30=23/30$. Now change the second exclusion
to $1\bmod 10$. Every integer in this class is odd, whereas every
multiple of $6$ is even. The overlap disappears and the proportion
falls to $22/30$. Even with the same moduli and the same number of
excluded residues, the answer depends on how the residues agree at
the shared prime $2$.

What proportion survives over a full period? How accurately does
that proportion describe a given interval, possibly much shorter
than the period? We address the second question. We compare the
interval density with the actual periodic density, allowing
arbitrary overlaps among the exclusions.

Let $2\le Y\le X$, with $X$ an integer, and let $I$ be any $X$
consecutive integers. For each $1\le q\le Y$ choose a set
$\Omega_q\subseteq\Z/q\Z$, possibly empty. Put
\[
 f(n)=\prod_{q\le Y}\big(1-\one_{\Omega_q}(n\bmod q)\big),
 \qquad F=\E f,\qquad F_I=\E_I f.
\]
Here $\E$ averages over any common period of the functions involved,
and $\E_I$ averages over $I$. All logarithms are natural.

A \emph{test} is a condition $n\bmod q_i\in S_i$, where
$S_i\subseteq\Z/q_i\Z$ and $1\le q_i\le Y$. We also allow a finite
ordered list of such tests with repetitions. A test \emph{hits} when
its condition holds. Taking $\Omega_q=\bigcup_{i:q_i=q} S_i$
preserves the set of integers hit. We keep the original order
when we need to know which test hits first. Write
\[
 U=1-f,\qquad p=\E U=1-F,\qquad p_I=\E_I U=1-F_I,\qquad
 \rho=\frac{\log X}{\log Y}.
\]
Thus $p$ is the proportion hit at least once. In the first example,
take $Y=10$ and $I=\{1,\ldots,12\}$, so $X=12$. Seven integers
in a period of length $30$ are hit. In $I$ the hits are $6,10,12$.
Hence $p=7/30$ and $p_I=3/12$. The hit proportion rises by $1/60$
and the surviving proportion falls by the same amount.

For a positive integer $r$ set $H_r=\sum_{j=1}^r1/j$.
Let $\omega(q)$ count distinct prime divisors, with $\omega(1)=0$.
Let $\bstar=0.296460\ldots$ be the unique positive solution of
\[
                 e^{4\bstar}-2e^{2\bstar}+e^{\bstar}=1.
\]

\begin{theorem}[Interval comparison]\label{thm:main}
Fix $0<\gamma<\bstar/2$. There is a constant $C_\gamma$ such that,
if $\omega(q_i)\le r$ for every test, $r\ge1$, then
\begin{equation}\label{eq:main}
 \rho\ge C_\gamma H_r^2\quad\Longrightarrow\quad
 |F_I-F|=|p_I-p|\le C_\gamma p e^{-\gamma\rho}.
\end{equation}
In particular the estimate holds for arbitrary systems as soon as
\begin{equation}\label{eq:general}
     \rho\ge C'_\gamma \big(1+\log(1+\log Y)\big)^2.
\end{equation}
\end{theorem}

Indeed $2^{\omega(q)}\le q$, so for the last assertion take
$r=\lceil\log Y/\log 2\rceil$ and use $H_r\le1+\log r$.
For example, one may take $\gamma=0.148$. The estimate is relative
to the \emph{hit} probability. For the survivors the error
is additive. There is a sharper exponent for each fixed $r$.
For instance one can take $0.215$ for moduli of the form
$p^a q^b$ with $p,q$ prime, by Corollary~\ref{cor:rank}.

A fixed bound on the number of prime factors is just one way of
making the threshold constant. For instance, the same conclusion
holds for products of arbitrarily long consecutive blocks of
primes. Section~\ref{sec:families} gives a more general hypothesis
in terms of which patterns of divisibility occur among the moduli.
It also proves a limitation of the cutoff method. We do not know
whether $\rho\to\infty$ alone suffices for vanishing absolute error
for all systems. Since $Y=X^{1/\rho}$, this asks whether every
bound $Y=X^{o(1)}$ suffices. Section~\ref{sec:amplification} shows that an affirmative
answer would already imply relative error $O(1/\rho)$ for hits.

To see why the distinction between the two errors matters, suppose that only $0$ is
allowed at each modulus. Write $M=\lcm(1,\ldots,\lfloor Y\rfloor)$
and take $I=\{1,\ldots,M-1\}$. Then $F=1/M$ and $F_I=0$.
The relative error in $F$ is one. This example satisfies
\eqref{eq:general} for large $Y$. Indeed, for $k=\lfloor Y\rfloor$
each $\binom{k}{j}$ divides $M$, since the formula for its valuation
at a prime has at most $\lfloor\log k/\log p'\rfloor$ summands
at that prime $p'$, each zero or one. Hence $M\ge 2^k/(k+1)$.

\begin{corollary}[Fixed powers]\label{thm:uniform}
Let $A>0$. For any fixed $0<c<\sqrt{\bstar/(2A)}$,
\begin{equation}\label{eq:uniform}
      \log Y\le c\sqrt{\log X}
       \quad\Longrightarrow\quad |F_I-F|\ll_{A,c}pY^{-A}.
\end{equation}
\end{corollary}
\begin{proof}
We have $\rho\ge(\log Y)/c^2$. For sufficiently large $Y$ this
implies \eqref{eq:general}. Take $Ac^2<\gamma<\bstar/2$.
For bounded $Y$ a nonempty union has $p\ge1/Y$, and the empty case
is exact.
\end{proof}

\subsection{How far can the moduli grow?}
Let $\Delta(X,Y)$ be the supremum of $|F_I-F|$ over systems and
intervals. Let $\Delta_r$ restrict the systems to $\omega(q_i)\le r$
and $\Delta_{\rm pr}$ to prime moduli alone.

\begin{theorem}[Range of the sieve]\label{thm:range}
Let $2\le Y=Y(X)\le X$ as $X\to\infty$. Then
\[
 \Delta(X,Y)\ll_A Y^{-A}\ \text{for every fixed }A>0
 \quad\Longleftrightarrow\quad
 \log Y=o(\sqrt{\log X}).
\]
If $\log Y/\sqrt{\log X}\to\infty$, then $Y^A\Delta(X,Y)\to\infty$
for every fixed $A>0$. For each fixed $0<\delta\le1$,
$\liminf_{X\to\infty}\Delta(X,X^\delta)>0$.
All these assertions hold also for $\Delta_{\rm pr}$.
For each fixed $r\ge1$,
\[
 \Delta_r(X,Y)=o(1)\quad\Longleftrightarrow\quad
                       \log Y=o(\log X).
\]
\end{theorem}

These are two different scales. For example, take
$Y=\exp((\log X)^{3/4})$. Equation~\eqref{eq:general} holds
eventually, so the worst error tends to zero. Yet no fixed power
saving in $Y$ is possible. The prime examples in Section~\ref{sec:sharpness} show why the two
scales differ. At each fixed power $Y=X^\delta$ their discrepancy
stays positive. To settle the unrestricted question it suffices to
show that, for some fixed $\delta>0$, the worst discrepancy stays
bounded away from one.

\subsection{Why keep the first hit?}
Every test that hits at $n$ supplies a \emph{witness}, the entire
class of $n$ modulo that test's modulus. For instance, $30$ has
two witnesses in our first example, the multiples of $6$ and the
multiples of $10$. If we test divisibility by $6$ first, we assign
$30$ to that test alone.

Write $U_i$ for the indicator that test $i$ is the first hit.
Then $U=\sum_i U_i$ with disjoint supports. On a witnessing class
$U$ is identically one, but $U_i$ can vary. For example, $10$ and
$30$ lie in the same class modulo $10$ and have different first
hits.

A character of order $d$, restricted to a class modulo $q$, has
order $d/\gcd(d,q)$ in the progression variable. A smooth cutoff
in this smaller order preserves a function that is constant on
the class. This fact lets one use the certainty that $U=1$ on a
witnessing class, even if the witness changes with the integer.

The difficulty is to pay for all these different cutoffs.
Smoothing the $U_i$ separately can destroy disjointness. Adding the errors by Cauchy--Schwarz
then costs a factor equal to the number of tests.
We instead write the cutoff at $(q,d)$ as an inner product
$v_q\cdot w_d$ of two bounded vectors. Give each integer the label
$v_{q_i}$ of its first hit and zero on a miss. The Fourier
coefficient of the sum of the smoothed indicators is then a single
inner product involving the Fourier coefficient of this label.
The norm estimate can be made before summing over frequencies.

The final step uses the two kinds of information a hit provides.
Write $W$ for this sum of smoothed first-hit indicators. On a miss
we have $W=0$. On a hit we can smooth the whole union using
\emph{any} witnessing progression and obtain exactly one there.
The difference between these two smoothings is small in mean
square. Since $W$ vanishes off the union, we have the identity
\[
 p_I=2F\E_I W+p^2-\E_I(W-p)^2+\E_I(U-W)^2.
\]
Here $W$ is real. Frequency spacing controls the linear and centered quadratic means. The last
term is already a squared error, so neither direction of the
comparison costs a square root.

Sections~\ref{sec:boolean} and~\ref{sec:encoding} bound the Fourier
spectrum of any bounded first-hit label. Sections~\ref{sec:cutoff}
and~\ref{sec:intervals} construct the vectors and prove
Theorem~\ref{thm:main}. The last part of Section~\ref{sec:intervals}
gives a sharp cutoff for systems with few distinct moduli. Section~\ref{sec:families} gives the extension
to families of bounded VC dimension and identifies a limitation of
the cutoff argument. Section~\ref{sec:apps} illustrates the estimates
with sparse residue sets, weighted tests and a graph on primes.
We prove the lower bounds in Section~\ref{sec:sharpness} and end
with the single-power reduction in Section~\ref{sec:amplification}.

\subsection{Related work}
Helfgott~\cite{Helfgott} asked for sieve bounds with composite,
possibly noncoprime moduli. Ruzsa~\cite[Theorems~I and~II]{Ruzsa} studied extremal
questions for sets of excluded divisors. S\'ark\"ozy~\cite[Section~4]{Sarkozy}
treated the arithmetic large sieve for several families of composite
moduli. Our objective is a comparison with the actual periodic density
for a prescribed system. Its usefulness as an upper bound depends on
what can be proved about that density.

For the restriction count we use two ideas from Boolean complexity.
One is H{\aa}stad's switching lemma, as presented by
O'Donnell~\cite[Section~4.4]{ODonnell}. The other is the decision-list
encoding of Lovett, Wu and Zhang~\cite[Algorithm~1]{LWZ}. We keep the
squared coefficient cost of each unsuccessful branch. The support
constraint and first-hit decomposition are related to the method
of Bazzi~\cite{Bazzi} and the observation of Wigderson recorded
by Razborov~\cite[remark after Theorem~7]{Razborov}. The progression cutoff and its use
with vector labels arose in parallel work on Erd\H os problem 25.
We give the argument here in full. The comparison concerns a fixed
system on an interval. In the original density question the active
list can change with the integer being tested.

\section{A weighted count on the cube}\label{sec:boolean}

How can one bit account for a digit with $\ell$ possible values?
In Section~\ref{sec:encoding} we start at a random residue and let
each bit decide whether to add a particular shift. Once we fix the
starting residue and the shifts, every congruence test becomes a
test on bits. Two tests may read many of the same bits. We give
each bit at the prime $\ell$ a cost proportional to $\log\ell$, so
the total cost for a test is proportional to the logarithm of its
modulus.

Let $\mathcal B$ be a finite set of bit positions.
A \emph{decision list} is a sequence of tests. Test $i$ reads the
bits in $S_i\subseteq\mathcal B$ and accepts an arbitrary set of
patterns there. On a uniform input $x\in\{0,1\}^{\mathcal B}$ let
$g(x)$ be the label of the first accepting test, or zero on a miss.
The labels lie in a real normed space and have norm at most one.
A hit can have label zero. Let $\nu$ be the probability of a hit.

Write $x^A$ for $x$ with the bits in $A$ flipped. On the face where
the bits outside $J$ are fixed, consider the alternating sum
\[
       D_J g(x)=\sum_{A\subseteq J}(-1)^{|A|}g(x^A).
\]
Changing the base corner of the face can change only its sign.
For example $D_{\{i,j\}}$ is the alternating sum around a square.
It vanishes if one of the two bits is irrelevant on that square.
More generally $2^{-|J|}D_J g(x)$ is, up to sign, the Walsh
coefficient on the full set of free bits of this restriction.

\begin{lemma}[Weighted restrictions]\label{lem:boolean}
Let $0<\beta<\bstar$ and assign weights $t_j\ge0$ to the bits so that
\[
       \prod_{j\in S_i}(1+t_j)\le e^\beta\qquad\text{for every test }i.
\]
Put $D(\beta)=e^{4\beta}-2e^{2\beta}+e^\beta$ and
$K_\beta=1+(e^{4\beta}-1)/(1-D(\beta))$. Then
\begin{equation}\label{eq:boolean}
 \sum_{J\subseteq\mathcal B}
       \left(\prod_{j\in J}\frac{t_j}{2}\right)
       \E_x\|D_Jg(x)\|^2\le K_\beta\nu .
\end{equation}
\end{lemma}

For labels in a real Hilbert space, the left hand side is
\begin{equation}\label{eq:restrict}
 \sum_{S\subseteq\mathcal B}\|\wh g(S)\|^2\prod_{j\in S}(1+2t_j),
 \qquad \wh g(S)=\E_x g(x)(-1)^{\sum_{j\in S}x_j}.
\end{equation}
Indeed the products of bit signs form an orthonormal basis, and
$D_J$ multiplies such a product by $2^{|J|}$ if $J\subseteq S$
and by zero otherwise. Apply Parseval and expand the product.
In particular, if each test reads at most $w\ge1$ bits we may take
$t_j=\beta/w$. The argument below uses the face sums directly.

\begin{proof}
For $J=\varnothing$ the squared sum is just $\|g(x)\|^2$. On each
positive-dimensional face we bound the squared sum by nonnegative
charges at the corners. Fix a corner and sum its charges over all
faces through it, with weights $t_J=\prod_{j\in J}t_j$. This sum
is bounded uniformly and vanishes on a miss, giving the factor
$\nu$ after averaging.
Write $S(x)$ for the bit set of the first hit at $x$, using the
empty set on a miss.

\smallskip
\noindent\emph{Selecting a group.}
On a face with $J\ne\varnothing$, choose a corner $y$ whose first
hit is as early as possible, giving misses the last position.
Set $B=J\cap S(y)$, $b=|B|$ and $K=J\setminus B$.
Every $y^T$ with $T\subseteq K$ has the same first hit as $y$.
Indeed the selected test still accepts, and no earlier one can
accept anywhere on this face. If the entire face consists of misses
the labels are all zero.

If $B$ is empty, $g$ is constant on the face and the sum vanishes.
If $B=J$, we use the trivial bound $\|D_Jg(y)\|^2\le4^b$ and stop.
Otherwise $K$ is nonempty. In the expansion over subsets of $B$,
the child with no flips is constant on the remaining bits and has
alternating sum zero. Hence
\begin{align}
 D_Jg(y)&=\sum_{\varnothing\ne A\subseteq B}(-1)^{|A|}D_Kg(y^A),
 \notag\\
 \|D_Jg(y)\|^2&\le (2^b-1)
          \sum_{\varnothing\ne A\subseteq B}\|D_Kg(y^A)\|^2.
          \label{eq:branch}
\end{align}
The selected test may still accept after we flip the bits in
a nonempty set $A$. We include all such sets in the upper bound.

\smallskip
\noindent\emph{Reading the choices from a complete string.}
We encode the recursion by a nonnegative charge $c(J,x)$.
Here $x$ is any complete string. Compute $B=J\cap S(x)$,
$b=|B|$, $K=J\setminus B$, and set
\[
 c(J,x)=\begin{cases}
  0 & B=\varnothing,\\
  4^b & B\ne\varnothing,\ K=\varnothing,\\
  (2^b-1)\displaystyle\sum_{\varnothing\ne A\subseteq B}c(K,x^A)
           & B,K\ne\varnothing .
 \end{cases}
\]
For every nonempty $J$ we claim
\begin{equation}\label{eq:charge}
       \|D_Jg(x)\|^2\le\sum_{T\subseteq J}c(J,x^T).
\end{equation}
Use induction on $|J|$. The sum on the right is independent of
the base corner. At the earliest corner $y$ the two stopping cases
are immediate. Otherwise apply induction on the right of
\eqref{eq:branch}. The resulting bound is
\[
 (2^b-1)\sum_{\varnothing\ne A\subseteq B}\sum_{T\subseteq K}
              c(K,(y^A)^T)=\sum_{T\subseteq K}c(J,y^T),
\]
because $S(y^T)=S(y)$ and the flips commute. This is part of
the nonnegative sum in \eqref{eq:charge}. In this form the encoding
needs no separate record of test indices. Each complete string
determines its own first hit.

\smallskip
\noindent\emph{Summing the charges.}
For a fixed complete string $x$ we can choose $B$ only inside
$S=S(x)$. A terminal group costs $4^bt_B$. For a continuing
group there are $2^b-1$ choices of $A$ in addition to the factor
$2^b-1$ in \eqref{eq:branch}. Its cost is thus
\[
          t_B(2^b-1)^2=4^bt_B(1-2^{-b})^2 .
\]
Write $A_u=\prod_{j\in S}(1+u t_j)$. The total terminal cost is
$A_4-1$, and the total continuation cost is
\[
  \sum_{B\subseteq S}t_B(2^{|B|}-1)^2
     = A_4-2A_2+A_1
     \le (A_2-1)^2+A_1-1\le D(\beta).
\]
Here $A_4\le A_2^2$, $1\le A_2\le A_1^2$ and $A_1\le e^\beta$.
Let $R=\max_x\sum_J t_Jc(J,x)$. For fixed $B$ and $A$ we
have $t_J=t_Bt_K$, and the remaining sum is bounded by
\[
 \sum_{K\subseteq\mathcal B\setminus S}t_Kc(K,x^A)
       \le\sum_{K\subseteq\mathcal B}t_Kc(K,x^A)\le R .
\]
Consequently
$R\le e^{4\beta}-1+D(\beta)R$, giving $R\le K_\beta-1$.
On a miss all charges vanish.

Average \eqref{eq:charge} over $x$. Each translate has the same
average, producing $2^{|J|}$ copies. After inserting the weights
in \eqref{eq:boolean} the nonempty $J$ therefore contribute at
most $R\nu$. The empty set contributes $\E\|g\|^2\le\nu$.
\end{proof}

The series
\[
        D(\beta)=\sum_{b\ge1}\frac{(4\beta)^b}{b!}(1-2^{-b})^2
\]
increases strictly from zero to infinity. This proves existence
and uniqueness of $\bstar$ in Section~\ref{sec:intro}.
For the numerical value, summing through $b=12$ and bounding
the remainder by $(4\beta)^{13}/(13!\,(1-4\beta/14))$ at the two
endpoints gives $0.296460<\bstar<0.296461$.

\section{From bit flips to exact periods}\label{sec:encoding}

Work on $\Z/M\Z$, where $M$ is a common multiple of all test moduli.
The dual group is $\Theta_M=(M^{-1}\Z)/\Z$. With $\ee(x)=\exp(2\pi ix)$,
our normalization is
\[
 \wh f(\theta)=\frac1M\sum_{n\bmod M} f(n)\ee(-n\theta),\qquad
 f(n)=\sum_{\theta\in\Theta_M}\wh f(\theta)\ee(n\theta).
\]
Enlarging the period by an integer factor adds only zero coefficients.
Write $d_\theta$ for the order of $\theta$, that is, its reduced
denominator. Under the Chinese remainder decomposition, a character factors over
the prime powers $\ell^e\parallel M$. Its local order at $\ell$ is
$\ell^{v_\ell(d_\theta)}$, since the local orders are pairwise coprime and
their product is $d_\theta$.

Give each congruence test a vector of norm at most one in a finite-dimensional real Hilbert space. Write
$G(n)$ for the vector assigned to the first hit, with $G(n)=0$ on
a miss. Take Fourier coefficients in the complexification, using
the Euclidean norm there.

\begin{theorem}[First-hit moment]\label{thm:moment}
For $0<\beta<\bstar$,
\begin{equation}\label{eq:moment}
 \sum_{\theta\in\Theta_M}\Norm{\wh G(\theta)}^2
          d_\theta^{\beta/\log Y}\le K_\beta p .
\end{equation}
The bound is independent of the number of tests and the dimension
of the vector space.
\end{theorem}

\subsection{One random shift per prime-power level}

Each prime power $\ell^a\mid M$, $a\ge1$, indexes one bit
$j=(\ell,a)$. Denote the set of these bits by $\mathcal B$ and put
\[
 J_d=\{(\ell,a)\in\mathcal B:\ell^a\mid d\}\qquad(d\mid M).
\]
The cost identity is
$\sum_{(\ell,a)\in J_d}\log\ell=\log d$.
For $\ell^e\parallel M$ choose $H_{\ell,a}$ uniformly in the subgroup
of $\Z/M\Z$ generated by
\[
                       M/\ell^{e-a+1}.
\]
Take all shifts independently and put
$n(x)=n+\sum_{j\in\mathcal B}x_j H_j$.
The corners of this cube may repeat residues or miss some entirely.
For each fixed corner $x$ and fixed shifts, varying $n$ uniformly
makes $n(x)$ uniform on $\Z/M\Z$.

Modulo $q\mid M$ a shift vanishes identically unless its bit belongs
to $J_q$. In fact the generator above contains the full part of $M$
away from $\ell$ and exactly $a-1$ factors $\ell$. For example,
when $M=12$ the three generators are $3,6,4$. A test modulo $6$ can
read the first and third bits. A test modulo $4$ can read the first
two.

The same divisibility tells us which Fourier coefficients a flip
detects. The character $\ee(\theta n)$ is trivial on the subgroup
for $j$ exactly when $j\notin J_{d_\theta}$. On any other subgroup
its average is zero. This is why each exponent in the reduced
denominator is counted.

\begin{lemma}[Averaged face sums]\label{lem:identity}
For any vector function $V$ on $\Z/M\Z$, put $g(x)=V(n(x))$.
For each fixed $x$ and $J\subseteq\mathcal B$, averaging over
uniform $n$ and the independent shifts gives
\begin{equation}\label{eq:identity}
 \E_{n,H}\|D_Jg(x)\|^2
    =2^{|J|}\sum_{\theta:\,J\subseteq J_{d_\theta}}
                 \|\wh V(\theta)\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
At frequency $\theta$ the alternating sum introduces the multiplier
\[
    \ee\left(\theta\sum_j x_j H_j\right)
        \prod_{j\in J}\big(1-\ee((1-2x_j)\theta H_j)\big).
\]
Use Parseval in $n$. The initial phase disappears. Each remaining
factor has mean squared modulus zero if the character is trivial
on its subgroup, and two otherwise. Independence gives the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:moment}]
Assign $1+t_{\ell,a}=\ell^{\beta/\log Y}$. For fixed $n,H$ each
test is a Boolean test on $J_{q_i}$ with
\[
         \prod_{j\in J_{q_i}}(1+t_j)=q_i^{\beta/\log Y}\le e^\beta .
\]
The resulting decision list has output $G(n(x))$. As $n$ ranges
uniformly over a period, so does $n(x)$ for fixed $x,H$. Thus the
average hit probability is $p$. Average Lemma~\ref{lem:boolean}
and insert \eqref{eq:identity}. The weight at $\theta$ becomes
\[
 \sum_{J\subseteq J_{d_\theta}}\prod_{j\in J}t_j
   =\prod_{j\in J_{d_\theta}}(1+t_j)=d_\theta^{\beta/\log Y}.
\]
This proves \eqref{eq:moment}.
\end{proof}

Write $\Pi_L$ for projection onto orders at most $L\ge1$,
and put $\|G\|_2^2=\E\|G(n)\|^2$. On the discarded orders $d_\theta>L$ the weight in
\eqref{eq:moment} is at least $L^{\beta/\log Y}$. Hence for labels
of norm at most $B$, Parseval and rescaling give
\begin{equation}\label{eq:tail}
 \|(1-\Pi_L)G\|_2^2\le B^2 K_\beta p\,L^{-\beta/\log Y}.
\end{equation}
With the scalar label one this applies to $U$ and also to the
discarded part of $f=1-U$, since the constant is retained.
This full-period estimate is all we need from this section for
Theorem~\ref{thm:main}. Its proof continues in Section~\ref{sec:cutoff}.
The next two subsections give an alternative encoding and a better
exponent when the number of prime factors is bounded.

\subsection{Why random digit trees give the same weights}
There is a second way to see the order transfer. It explains the
importance of using prefixes for prime powers. At each $\ell^e\parallel M$
draw a binary tree of depth $e$. Independently label each nonroot node
by a uniform base-$\ell$ digit. The first $a$ bits at $\ell$ select
a path to depth $a$. Use the labels on that path as the first $a$
digits, least significant first, and combine all the residues by CRT.
Write $N(x)$ for the result. For fixed $x$, the random labels make
$N(x)$ uniform on $\Z/M\Z$.

Suppose two inputs share exactly $b$ initial bits at $\ell$. Their
residues there are conditionally independent uniform lifts of a
common residue modulo $\ell^b$. After the paths separate, subsequent
inputs may agree but their nodes are distinct. Labelling just the
two possible outgoing bits once at each depth would lose this property.
A character of local order above $\ell^b$ averages to zero on the
lifts. Two characters of lower or equal order descend to the common
residue, where orthogonality applies. Thus
\[
 \E_{\rm labels}\,\ee(\theta N(x)-\phi N(y))
  =\one_{\theta=\phi}\one_{x|_{J_{d_\theta}}=y|_{J_{d_\theta}}}.
\]
Expanding $V$ in characters and squaring the alternating sum now gives
\eqref{eq:identity} for this encoding too. If $J\subseteq J_{d_\theta}$
only identical flip sets survive, giving $2^{|J|}$. Otherwise a bit
in $J\setminus J_{d_\theta}$ pairs terms of opposite sign.
Equivalently, for $g=V\circ N$ one has
\[
 \E_{\rm labels}\|\wh g(S)\|^2
   =\sum_{\theta:\,S\subseteq J_{d_\theta}}
        2^{-|J_{d_\theta}|}\|\wh V(\theta)\|^2 .
\]
Indeed the indicator of agreement on $J_d$ is the product over
$j\in J_d$ of $(1+(-1)^{x_j+y_j})/2$. Expanding that product
and averaging against the Walsh sign of $S$ in both variables
extracts precisely the displayed coefficient.

\subsection{A larger exponent for moduli with few prime factors}\label{sec:rank}

Suppose each modulus has at most $r$ distinct prime factors.
The use of separate bits at the same prime has a small cost in
Theorem~\ref{thm:moment}. We can exclude faces that use two of
these bits and redistribute their weight exactly. Define
\[
 D_r(\beta)=(4e^{\beta/r}-3)^r-2(2e^{\beta/r}-1)^r+e^\beta
\]
and let $\beta_r$ be the positive solution of $D_r(\beta_r)=1$.

\begin{proposition}\label{prop:rank}
If $\omega(q_i)\le r$, \eqref{eq:moment} and \eqref{eq:tail} hold for
$0<\beta<\beta_r$ with
\[
              K_{r,\beta}=1+
               \frac{(4e^{\beta/r}-3)^r-1}{1-D_r(\beta)}
\]
in place of $K_\beta$. We have $\bstar<\beta_r\le\log2$,
$\beta_1=\log2$ and $\beta_2=2\log((8+\sqrt{10})/9)$.
\end{proposition}
\begin{proof}
Put $\alpha=\beta/\log Y$ and assign
$t_{\ell,a}=\ell^{a\alpha}-\ell^{(a-1)\alpha}$.
In \eqref{eq:boolean} sum only over sets $J$ using at most one
level at each prime. The proof of \eqref{eq:charge} is unchanged.
When adding up the charges, allow all such group choices inside
$S(x)$ and then all such remaining sets outside $S(x)$.
This can only increase the sum, since a collision of primes between
two groups is allowed in this upper bound.

On $J_q$ the generating function for a single group is now
\[
 A_c=\prod_{\ell\mid q,\ \ell\ {\rm prime}} (1+c u_\ell),
 \qquad u_\ell=\sum_{a=1}^{v_\ell(q)} t_{\ell,a}
                 =\ell^{\alpha v_\ell(q)}-1 .
\]
For $c=1$ we get $q^\alpha$. The same calculation on
$J_{d_\theta}$ thus gives exactly the required order weight,
by \eqref{eq:identity}. The terminal and continuation costs are
$A_4-1$ and $A_4-2A_2+A_1$.

To bound them, pad the $u_\ell$ by zeros to length $r$. Write
$x=e^{\beta/r}$, $y=A_2^{1/r}$. We have
\[
       A_1\le x^r,\qquad y\le 2x-1,\qquad A_4\le (2y-1)^r .
\]
Indeed for $a_i\ge1$ of geometric mean $z$,
$\prod_i(2a_i-1)\le (2z-1)^r$, by applying the arithmetic-geometric
mean inequality to $2-1/a_i$ and then to $1/a_i$.
Apply this with $a_i=1+u_i$ and $a_i=1+2u_i$.
The function $(2y-1)^r-2y^r$ is nondecreasing on $y\ge1$.
This gives the claimed two costs and the same geometric summation.

Finally, $D_r$ is the continuation sum for $r$ equal weights
$u=e^{\beta/r}-1$. Its expansion has positive coefficients in
all degrees $1,\ldots,r$, with coefficient $\binom rj(2^j-1)^2$
at $u^j$. Hence it increases from zero to infinity and is at
least $e^\beta-1$. For $\beta>0$ it is strictly below $D(\beta)$
by the strict inequality $A_2<A_1^2$ in the proof of
Lemma~\ref{lem:boolean}. This proves the bounds on the root.
For $r=1,2$ the polynomials are $u$ and $2u+9u^2$, respectively.
\end{proof}

The first-hit moment cannot hold at $\beta=\log 2$ even for prime
moduli. To see this, take $m$ distinct primes in $[Y/256,Y]$, with
$Y$ so large that $\log Y\ge m$. Such primes exist by the supply
estimate in Section~\ref{sec:sharpness}. At each prime $q_i$ choose
a proportion $p_i$ of residues within $1/q_i$ of $1/\sqrt m$, and
give the hits distinct orthogonal unit labels. By independence and
Parseval in each coordinate the moment is
\[
 \sum_{i=1}^m
 \big(p_i^2+\lambda_i p_i(1-p_i)\big)
 \prod_{j<i}\big((1-p_j)^2+\lambda_j p_j(1-p_j)\big),
 \qquad \lambda_i=q_i^{(\log 2)/\log Y}.
\]
Indeed each term uses the failures before $i$ and the success at
$i$, and a nonconstant local character contributes order $q_i$.
Here $\lambda_j=2+O(1/m)$ and $p_j\sim1/\sqrt m$ uniformly.
The factor for $j<i$ is
$1-p_j^2+(\lambda_j-2)p_j(1-p_j)=1+O(1/m)$.
For large $m$ the product is therefore at least
$(1-C/m)^m\gg1$ for some absolute $C$. Each summand is
$\gg1/\sqrt m$, so the moment grows at least as $\sqrt m$. This growth
concerns the vector moment. It gives no upper limit of
$(\log 2)/2$ on the discrepancy rate.

\section{One cutoff for each witnessing progression}\label{sec:cutoff}

Let $Q>1$, $0<\delta<1$ and $L=Q^{1-\delta}$. We need a
family of operators $\mathcal S_q$ indexed by the test moduli. Each operator
must preserve a function on every class modulo $q$ on which the
function is constant. We also want $\mathcal S_q$ to retain every frequency
of order at most $L$ and to remove orders above $YQ$.
The next construction makes the transition smooth enough to
control all the operators together.

\begin{lemma}\label{lem:cutoff}
Suppose $\omega(q_i)\le r$, $r\ge1$, and
\[
      32 H_r^2\eta\le\delta^2,\qquad \eta=\frac{\log Y}{\log Q}.
\]
There exists a function $\psi$ equal to one
on $(-\infty,1-\delta]$ and zero on $[1,\infty)$ such that
\begin{equation}\label{eq:factor}
 A(q,d):=\psi\left(\frac{\log(d/\gcd(d,q))}{\log Q}\right)
       =v_q\cdot w_d .
\end{equation}
Here $q$ ranges over test moduli and $d$ over positive integers.
The vectors lie in a finite-dimensional real space and satisfy
\[
    \|v_q\|,\|w_d\|\le\sqrt2,\qquad w_d=0\quad(d>YQ).
\]
\end{lemma}

\begin{proof}
We will use M\"obius inversion to separate $q$ from $d$. Each
divisor $h$ in the factorization will then require one difference
of $\psi$ for every distinct prime dividing $h$. Since $h$ divides
a test modulus, $r$ successive averages suffice to control all
these differences.

Let $\psi(u)$ be the probability that
$1-\delta+\sum_{j=1}^r Z_j\ge u$, where the $Z_j$ are independent
uniform variables on $[0,\delta/(jH_r)]$. The widths sum to
$\delta$, giving the two flat parts of the cutoff.

Use one coordinate for every $h$ dividing at least one test
modulus. For $s=\omega(h)$ set
\[
 B_h=s!\prod_{\ell\mid h,\ \ell\ {\rm prime}}
                              \frac{\log\ell}{2\log Y}.
\]
In particular $B_1=1$. Put $v_q(h)=\one_{\{h\mid q\}}\sqrt{B_h}$.
Set $w_d(h)=0$ unless $h\mid d$, in which case set
\[
 w_d(h)= B_h^{-1/2}
       \sum_{a\mid h}\mu_{\rm Mob}(h/a)
                         \psi\left(\frac{\log(d/a)}{\log Q}\right),
\]
where $\mu_{\rm Mob}$ is the M\"obius function. The shared
coordinates are precisely the divisors of $\gcd(d,q)$.
M\"obius inversion gives the inner product in \eqref{eq:factor}.
Any nonzero summand requires $d<aQ\le YQ$.

The sum defining $\sqrt{B_h}\,w_d(h)$ is a mixed difference of
$\psi$ starting at $\log(d/h)/\log Q$, with one step
$\log\ell/\log Q$ per distinct prime divisor $\ell$ of $h$.
This follows by writing $a=h/b$ and retaining squarefree $b$.
For example, $h=12$ gives differences with steps from $2$ and
$3$, starting at $\log(d/12)/\log Q$. The four terms have
$a=12,6,4,2$ and signs $+,-,-,+$.

A running average of a bounded function over $[x-l,x]$ changes by
at most $2t/l$ times its supremum norm when $x$ increases by $t$.
Indeed, the two endpoint intervals have length $t$ each.
Translations commute with running averages. Apply one difference
to each of the first $s$ averages defining $\psi$, leaving the
others applied to a step function bounded by one. Thus
\[
 \big|\sqrt{B_h}\,w_d(h)\big|
   \le \left(\frac{2H_r}{\delta}\right)^s s!
      \prod_{\ell\mid h,\ \ell\ {\rm prime}}\frac{\log\ell}{\log Q}.
\]
Squaring and dividing by $B_h$ leaves a factor $8H_r^2\eta/\delta^2$
per prime in front of $\log\ell/\log Q$. By hypothesis this
factor is at most $1/4$, so
\[
             |w_d(h)|^2\le s!\prod_{\ell\mid h,\ \ell\ {\rm prime}}
                                   \frac{\log\ell}{4\log Q}.
\]

To sum these bounds, observe that for any positive integer $u$,
\[
 s!\sum_{\substack{h\mid u\\\omega(h)=s}}
       \ \prod_{\ell\mid h,\ \ell\ {\rm prime}}\log\ell
             \le(\log u)^s .
\]
Indeed, in the power of $\sum_{\ell\mid u}v_\ell(u)\log\ell$
over primes, the terms with distinct indices on expansion give
exactly the left side. Each exponent $v_\ell(u)$ counts the
positive choices for the exponent of $\ell$ in $h$. For $s=0$
both sides mean one. Apply this with $u=q\le Y$ and then with
$u=d\le YQ$. Since $\eta\le1$, we obtain
\[
 \|v_q\|^2\le\sum_{s\ge0}2^{-s}=2,\qquad
 \|w_d\|^2\le\sum_{s\ge0}\left(\frac{1+\eta}{4}\right)^s\le2 .
\]
\end{proof}

Define $\mathcal S_q$ by the multiplier $A(q,d_\theta)$ at frequency $\theta$.
On the class $n=a+qj$ the character $\ee(n\theta)$ becomes
$\ee(a\theta)\ee(jq\theta)$, whose order in $j$ is
$d_\theta/\gcd(d_\theta,q)$. Hence characters collapsing to
the same frequency on the class receive the same multiplier.
Restricting $\mathcal S_q V$ to the class is exactly the result of
applying the cutoff to the restriction of $V$. In particular
\begin{equation}\label{eq:constant}
   V\equiv c\ \text{on a class modulo }q
       \quad\Longrightarrow\quad \mathcal S_q V\equiv c\ \text{there}.
\end{equation}
This includes $c=0$. For example, if $q=6$, orders 4 and 12
both reduce to order 2 on the progression. Cutting off by their
original orders could separate terms that cancel on the class.

\section{Comparison with an interval}\label{sec:intervals}

\subsection{Two estimates from frequency spacing}
We give an elementary form of the large sieve estimate. Smoothing
the endpoints over $O(T^2)$ integers suffices here. For sharper
constants one can instead apply the cosecant inequality of
Montgomery and Vaughan~\cite[Theorem~1, (1.2)]{MV} to the geometric sum.

\begin{lemma}\label{lem:spacing}
Let $P$ be a finite sum of rational frequencies with reduced
denominators at most $T\ge2$, with scalar or vector coefficients.
Then
\[
 \left|\E_I\|P\|^2-\|P\|_2^2\right|
       \ll \frac{T^2}{X}\|P\|_2^2 .
\]
\end{lemma}
\begin{proof}
It suffices to prove the result for each scalar coordinate.
Write $I=[a,a+X-1]\cap\Z$, $H=\lceil T^2\rceil$, and average
the translates by $0,\ldots,H-1$ of the indicator of an interval $J$.
With $J=[a-H+1,a+X-1]\cap\Z$ the resulting weight majorizes $\one_I$.
With $J=[a,a+X-H]\cap\Z$ it minorizes $\one_I$, taking the empty
interval when $X<H$. In either case the weight has mass $X+O(H)$.

For distinct frequencies $\theta,\phi$ put
$u=\|\theta-\phi\|_{\RZ}=\min_{k\in\Z}|\theta-\phi-k|$.
A geometric sum over any interval has modulus at most $1/(2u)$
at their difference. The average over translates introduces a
second such sum divided by $H$, so the off-diagonal entry in
the weighted square has modulus at most $1/(4Hu^2)$.
Distances between distinct frequencies are at least $T^{-2}$
by putting the fractions over a common denominator. On either
side of a fixed frequency, up to a half-circle, the scaled
distances $t=Hu$ start at least at one and differ by at least one.
Since
\[
 \frac{1}{4Hu^2}=\frac{H}{4t^2}
        \le H\left(\frac1t-\frac1{t+1}\right),
\]
each side contributes at most $H$ to the absolute row sum.
Using $2|ab|\le |a|^2+|b|^2$ on the coefficients and Parseval,
the off-diagonal terms contribute at most $2H\|P\|_2^2$ in
absolute value. The mass differs from $X$ by at most $H$, so
the two weights bound the interval average from above and below
with error at most $(3H/X)\|P\|_2^2$.
\end{proof}

For a linear average one can save another factor of $\sqrt T$.
Indeed the geometric sum bound and Cauchy--Schwarz give
\begin{equation}\label{eq:linear}
 |\E_I P-\E P|\ll X^{-1}\|P\|_2
       \left(\sum_{2\le d\le T}\sum_{1\le a\le d/2}
                      \frac{d^2}{a^2}\right)^{1/2}
       \ll X^{-1}T^{3/2}\|P\|_2,
\end{equation}
pairing opposite arcs and dropping the coprimality condition.

\subsection{A comparison for any factored cutoff}
The cutoff leaves orders up to $L$ unchanged and removes those
above $T$. There are two costs. For polynomials of orders at most
$T$, frequency spacing bounds the relative error in the mean
square by a constant times $D=T^2/X$.
The tail estimate~\eqref{eq:tail} supplies a factor
$R=L^{-\beta/\log Y}$ for the discarded mass. To use the latter
estimate on $I$, we need the preservation property~\eqref{eq:constant}.

\begin{proposition}\label{prop:comparison}
Suppose $1\le L\le T$, $T\ge Y$ and for each test modulus $q$
we have an operator $\mathcal S_q$ satisfying \eqref{eq:constant}.
Its multiplier at order $d$ is $v_q\cdot w_d$, equal to one
for $d\le L$, with
\[
 \|v_q\|\le1,\qquad \|w_d\|\le B,\qquad w_d=0\quad(d>T),
 \qquad B\ge1 .
\]
For $0<\beta<\bstar$ put
\[
       D=\frac{T^2}{X},\qquad R=L^{-\beta/\log Y}.
\]
Then
\begin{equation}\label{eq:comparison}
 |F_I-F|\ll_\beta DpF+(1+D)p B^2 R .
\end{equation}
\end{proposition}

\begin{proof}
The empty list is immediate. Since the multipliers are real and
depend only on order, opposite frequencies receive equal multipliers.
Our polynomials below are therefore real on integers. We can assume
$p>0$, so $p\ge1/Y$. Let $U_i$ indicate the first
hit at test $i$, and form
\[
      G=\sum_i v_{q_i}U_i,\qquad
      W=\sum_i \mathcal S_{q_i}U_i,\qquad P=\Pi_L U.
\]
Each $U_i$ vanishes on every class outside the hit set of its
own test. By \eqref{eq:constant} the summand $\mathcal S_{q_i}U_i$
does too. Thus $W=0$ on every miss. Its mean is $p$.
On orders at most $L$ its coefficients equal those of $P$,
since every multiplier is one there. On higher orders
\begin{equation}\label{eq:sum}
     \wh W(\theta)=\sum_i (w_{d_\theta}\cdot v_{q_i})\wh U_i(\theta)
                   =w_{d_\theta}\cdot\wh G(\theta).
\end{equation}
Thus the sum over tests takes place before we square the norm.
By \eqref{eq:tail},
\begin{equation}\label{eq:Wtail}
   \|W-P\|_2^2\le B^2\|(1-\Pi_L)G\|_2^2\ll_\beta p B^2 R,
   \qquad \|U-P\|_2^2\ll_\beta pR .
\end{equation}
In particular $\|U-W\|_2^2\ll_\beta pB^2R$ over a period.

\smallskip
\noindent\emph{Controlling the same squared error on the interval.}
Form the vector polynomial $Z$ with Fourier coefficients
$w_{d_\theta}\wh U(\theta)$ for $d_\theta>L$ and zero otherwise.
By \eqref{eq:Wtail}, $\|Z\|_2^2\le B^2\|U-P\|_2^2\ll_\beta p B^2R$.
For every test modulus $q$,
\[
                         \mathcal S_q U=P+v_q\cdot Z.
\]
At a hit choose a witnessing test. The union indicator is
identically one on the corresponding class, so \eqref{eq:constant}
gives $|1-P|=|v_q\cdot Z|\le\|Z\|$ at that integer.
On a miss $U=W=0$. Consequently on \emph{all} integers,
\[
          |U-W|^2\le 2|W-P|^2+2\|Z\|^2 .
\]
Set $E=(W-P)^2+\|Z\|^2$ and $e=\E E\ll_\beta p B^2R$.
This polynomial envelope can be averaged on either set since
both $W-P$ and $Z$ have orders at most $T$. In particular
\begin{equation}\label{eq:local}
 0\le\E_I(U-W)^2\le 2\E_I E\le 2(1+O(D))e,
 \qquad 0\le\E(U-W)^2\le2e .
\end{equation}

\smallskip
\noindent\emph{One identity for both signs.}
The support condition gives $UW=W$. As $U^2=U$ we have
\begin{equation}\label{eq:center}
 U=2(1-c)W+c^2-(W-c)^2+(U-W)^2
 \qquad(c\in\mathbb R).
\end{equation}
Taking periodic means at $c=0,p$ gives
\[
 \E W^2=p+\E(U-W)^2,\qquad
 \E(W-p)^2=pF+\E(U-W)^2 .
\]
In particular $\|W\|_2\ge\sqrt p\ge1/\sqrt T$, so
\eqref{eq:linear} gives $|\E_I W-p|\ll D\|W\|_2^2$.
Now subtract the periodic mean of \eqref{eq:center} at $c=p$
from its interval mean. The linear term comes with a factor $2F$.
Lemma~\ref{lem:spacing} controls the centered square, and
\eqref{eq:local} controls the last term directly. We obtain
\[
 |p_I-p|\ll DF(p+2e)+D(pF+2e)+(1+D)e
          \ll DpF+(1+D)e.
\]
In fact, writing $D_0=3\lceil T^2\rceil/X$, the finite bound is
\begin{equation}\label{eq:finite}
  |p_I-p|\le 3D_0 pF+(2+8D_0)\,2B^2 K_\beta pR.
\end{equation}
To check constants, put $H=\lceil T^2\rceil$ and
$t=H\|\theta\|_{\RZ}$ for each nonzero frequency of $W$. The
squared geometric sum is at most $H^2/(4t^2)$. On each side of
zero the $t$'s start at $H/T\ge T$ and are spaced at least one
apart. Summing $1/(4t^2)\le1/t-1/(t+1)$ gives at most $H^2/T$
on each side. Cauchy--Schwarz now gives
\[
 |\E_I W-p|\le\frac{\sqrt2 H}{X\sqrt T}\|W\|_2
                    \le D_0\|W\|_2^2,
\]
since $\|W\|_2^2\ge1/T$. Also $e\le2B^2 K_\beta pR$ and both means
of $(U-W)^2$ lie in $[0,2(1+D_0)e]$. Substitution in
\eqref{eq:center} gives \eqref{eq:finite} and hence
\eqref{eq:comparison}. The small quantity $e$ enters
to the first power because the remainder in \eqref{eq:center} is
already a square.
\end{proof}

\subsection{Applying the smooth cutoff}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The empty union gives equality. Otherwise $p\ge 1/Y$.
With $Q=X^u$, increasing $u$ improves the tail bound but raises
the spacing cost $(YQ)^2/X$. We take $u$ just below $1/2$ and
keep $L$ close to $Q$ on the logarithmic scale. More precisely,
choose parameters, depending only on $\gamma$, with
\[
 0<\beta<\bstar,\qquad 0<u<1/2,\qquad 0<\delta<1,\qquad
                   \beta u(1-\delta)>\gamma .
\]
This is possible since $\gamma<\bstar/2$. Take
$Q=X^u$, $L=Q^{1-\delta}$ and $T=YQ$.
Since $\eta=1/(u\rho)$, the assumption $\rho\ge C_\gamma H_r^2$
makes Lemma~\ref{lem:cutoff} applicable for
$C_\gamma\ge32/(u\delta^2)$. Dividing its $v_q$ by $\sqrt2$ and
multiplying its $w_d$ by $\sqrt2$ gives $B=2$ in Proposition~\ref{prop:comparison}.
Here $R=\exp(-\beta u(1-\delta)\rho)\le e^{-\gamma\rho}$.

It suffices to check $D\ll_\gamma e^{-\gamma\rho}$.
Writing $a=1-2u>0$, we have $D=X^{-a+2/\rho}$.
Take $C_\gamma\ge4/a$ and $\log Y\ge2\gamma/a$. Then
$D\le X^{-a/2}\le e^{-\gamma\rho}$, as required.
For the excluded bounded values of $Y$, a bounded common period
gives $|F_I-F|\ll_\gamma X^{-1}$. This is $O_\gamma(p e^{-\gamma\rho})$
since $p\ge 1/Y$ and $\gamma<\log 2\le\log Y$.
\end{proof}

\begin{corollary}\label{cor:rank}
For fixed $r$ the conclusion of Theorem~\ref{thm:main} holds for
every $0<\gamma<\beta_r/2$, with a constant depending on $r,\gamma$.
In particular one can take $\gamma=0.215$ when each modulus has
at most two distinct prime factors.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:rank} in both estimates of the squared
tail. Choose $2\gamma<\beta<\beta_r$ and proceed as above.
For the numerical assertion, $e^{0.215}<1.24$ by the exponential
series, and $2(0.24)+9(0.24)^2<1$.
\end{proof}

\subsection{A sharp cutoff for few distinct moduli}\label{sec:counts}
For a small number of distinct moduli we can use a sharp cutoff
at any order $Q\ge1$. No lower bound on $\rho$ is needed.

\begin{corollary}\label{thm:quant}
Let $m\ge1$ be the number of distinct test moduli. For $Q\ge1$ and
$0<\beta<\bstar$, put $T=YQ$, $D=T^2/X$. Then
\[
    |F_I-F|\ll_\beta DpF+(1+D)mp\,Q^{-\beta/\log Y}.
\]
\end{corollary}
\begin{proof}
Index the coordinates by distinct test moduli and take $v_q$ to
be the corresponding unit vector. Put
$w_d(q)=\one_{\{d/\gcd(d,q)\le Q\}}$. This multiplier retains all
orders at most $Q$ and respects \eqref{eq:constant} by the same
restriction argument as in Section~\ref{sec:cutoff}. We have
$w_d=0$ for $d>YQ$ and $\|w_d\|\le\sqrt m$. Apply
Proposition~\ref{prop:comparison} with $L=Q$ and $B=\sqrt m$.
\end{proof}

For instance, if $p>0$ and $D=o(1)$, the relative error for the
hits is $o(1)$ as soon as $mQ^{-\beta/\log Y}=o(1)$.
The smooth cutoff avoids the factor $m$ when $\rho$ is sufficiently
large compared with $H_r^2$.

\section{Which families of witnesses suffice?}\label{sec:families}

The number of prime factors of one modulus can be a poor measure
of the difficulty of choosing a witness. Consider the products of
consecutive blocks in some ordering of the primes. Any one block
may be long. But on three specified primes there is a pattern we
cannot see, namely the two endpoints without the middle one. This
observation suffices for a constant threshold in $\rho$.

For a family of sets, a \emph{trace} on $J$ consists of the distinct
intersections of its members with $J$. The family \emph{shatters} $J$
if every subset occurs. Its VC dimension is the largest size of a
shattered set, taken as zero for the empty family. Apply this to
the sets $J_{q_i}$ of prime-power levels defined in
Section~\ref{sec:encoding}. Two levels of the same prime cannot
be shattered. Hence the dimension is at most $\max_i\omega(q_i)$.

\begin{theorem}\label{thm:vc}
In Theorem~\ref{thm:main} one may replace the hypothesis on $\rho$
by
\[
             \rho\ge C_\gamma\log^2(2+v),
\]
where $v$ is the VC dimension of the sets of levels.
More generally, fix $A\ge1$ and choose any multiples $b_i$ of
the $q_i$ with $b_i\le Y^A$. One may use the dimension of the
$J_{b_i}$ instead, allowing the constants to depend also on $A$.
\end{theorem}

The consecutive blocks have dimension at most two. Unions of at
most $b$ blocks have dimension at most $2b$, by the alternating
pattern on $2b+1$ points. If any given $a$ primes divide at most
$m$ distinct test moduli in common, then $v\le a+\log_2 m$ for
$m\ge1$. Indeed any $a$ positions in a shattered set of size
$v\ge a$ must occur together in at least $2^{v-a}$ distinct rows.
For each fixed dimension bound $v\ge1$ the vanishing criterion in
Theorem~\ref{thm:range} therefore holds as well, since the prime
examples have dimension at most one.

\subsection{Interpolation on a trace}
The link with the cutoff is the identity
\[
 \log\frac{d}{\gcd(d,q)}
   =\log d-\sum_{(\ell,a)\in J_d\cap J_q}\log\ell .
\]
Here we may enlarge the common period to include $d$. For fixed
$d$ only the trace of the rows $J_q$ on $J_d$ matters. We first
interpolate a function on a small trace. We then use this
interpolation to bound the cost of factoring the high frequencies
of the cutoff.

The following argument uses partial identification,
as in Wigderson and Yehudayoff~\cite[p.~36, footnote~4]{WY}.

\begin{lemma}\label{lem:interpolate}
On $M\ge1$ distinct binary words of length $n\ge1$ every complex
function bounded in modulus by $D$ agrees with a multilinear
polynomial of degree at most $b=\lfloor\log_2 M\rfloor$ whose
sum of absolute coefficients is at most $2D(8n)^b$.
\end{lemma}
\begin{proof}
Give the words complex masses of total absolute value one. For
each position choose the less frequent bit by \emph{number of
words}, breaking ties arbitrarily. If for some position the chosen
side has at least $1/(4n)$ of the absolute mass, restrict to it,
renormalize and repeat. There can be at most $b$ steps since the
number of words at least halves. When no position qualifies,
more than three quarters of the absolute mass is on the word
avoiding all chosen sides. The signed total then has modulus at
least $1/2$. The product of the literals used in the restrictions
thus pairs with the original masses to modulus at least $(4n)^{-b}/2$.
Expanding at most $2^b$ monomials gives one monomial pairing to
modulus at least $(8n)^{-b}/2$.

If the vector of prescribed values were outside the image of the
claimed coefficient ball, separate it strictly by a real linear
functional. Write the functional as the real part of pairing with
complex masses and normalize as above. By the monomial just found,
using an appropriate phase, the supremum on the image is at least
$D$, whereas the prescribed values give at most $D$.
\end{proof}

\subsection{Two bounds for an oscillatory matrix}
We will expand the cutoff in a Fourier series in the variable
$\log(d/\gcd(d,q))/\log Q$. Write $t$ for a frequency in this
expansion. The original frequency $\theta$ of a function of the
integer $n$ enters here only through its order $d=d_\theta$.

Write $\gamma_2(H)$ for the minimum product of the maximum row and
column vector norms in a Hilbert space factorization of a finite
matrix $H$. We may use complex vectors and a bilinear pairing.
For a real matrix, taking the real part gives a real factorization
at the same cost. Orthogonal sums after balancing the norms give
the triangle inequality, and tensor products give submultiplicativity
for entrywise products. For convergent sums of costs we can use
the Hilbert direct sum and project onto the span of the rows.

\begin{lemma}\label{lem:oscillatory}
Give a finite ground set positive weights $a_i$. Suppose the rows
$R$ have total weight at most $\eta\le1$ and VC dimension at most
$v$, and the columns $C$ have total weight at most two. Put
$z(R,C)=\sum_{i\in R\cap C}a_i$. For real $t$ we have
\begin{align}
 \gamma_2(e^{it z})&\le \exp(|t|\sqrt{2\eta}), \label{eq:slow}\\
 \gamma_2(e^{it z})&\le \exp\{C_0(v+1)\log^2(2+|t|)\}
                        \qquad(|t|\ge v+1),\label{eq:fast}
\end{align}
where $C_0$ is absolute.
\end{lemma}
\begin{proof}
For \eqref{eq:slow} use entries $\sqrt{a_i}$ on each set to
factor $z$, then expand the exponential. For \eqref{eq:fast}
we can take $t\ge v+1$ by conjugation. For a given column $C$
sample $S\subseteq C$ independently with inclusion probabilities
$\pi_i=\min(1,t^2a_i)$. On the trace of the rows put $x_i=\one_{i\in R}$.
The random product
\[
             \prod_{i\in S}\left(1+\frac{e^{it a_i}-1}{\pi_i}x_i\right)
\]
has mean $e^{it z}$ by independence. Factors with $\pi_i=1$
have modulus one. Each remaining factor has squared modulus at
most $1+t^2a_i^2/\pi_i^2=1+1/t^2$, using the nonpositive real
part of $e^{it a_i}-1$. Thus the product is bounded in modulus
by $\exp(n/(2t^2))$ for $n=|S|$.

The trace has size at most $\sum_{j\le v}\binom nj\le (n+1)^v$.
Indeed, deleting one position gives a trace of dimension at most
$v$, and the words with both extensions form a family of dimension
at most $v-1$. Induction gives the binomial sum, and subsets of
size at most $v$ can be encoded by sorted lists padded with zeros.
Apply Lemma~\ref{lem:interpolate} on this trace, taking just the
constant one for $n=0$. Write $c_J(S)$ for the coefficient of the
monomial indexed by $J\subseteq S$. For $j=|J|$ we have
\[
       t^{2j}|c_J(S)|
           \le H\exp(2n/t^2),\qquad
       H=\exp\{C_1(v+1)\log^2(2+t)\}.
\]
To check this, $j\le b\le v\log_2(n+1)$ for a nonzero coefficient.
For $n\le(2+t)^4$ use the lemma directly. For larger $n$,
$b\log(8nt^2)\ll t\log^2(n+2)\le n/t^2$ once $n$ exceeds
an absolute constant, since $t\le n^{1/4}$.

Average this polynomial over the samples in the column and write
$u_C(J)$ for the resulting coefficient, zero unless $J\subseteq C$.
Condition on $J\subseteq S$, which has probability at most
$t^{2j}\prod_{i\in J}a_i$. The remaining independent draws give
\[
 \E\exp(2|S\setminus J|/t^2)
         \le\exp\{2t^2(e^{2/t^2}-1)\}\ll1 .
\]
Consequently $|u_C(J)|\ll H e^{2j}\prod_{i\in J} a_i$.
Take row coordinates $\one_{J\subseteq R}\prod_{i\in J}\sqrt{a_i}$
and column coordinates $u_C(J)/\prod_{i\in J}\sqrt{a_i}$.
Their pairing evaluates the averaged polynomial. The squared row
norm is at most $e^\eta$, and the squared column norm is at most
a constant times
$H^2\prod_{i\in C}(1+e^4a_i)\le H^2\exp(2e^4)$.
This proves \eqref{eq:fast}.
\end{proof}

\subsection{Building the cutoff from the two bounds}
The first estimate has a small coefficient of $|t|$ in the
exponent. The second is useful far out, where it allows the
Fourier coefficients of a compactly supported cutoff to dominate
the cost.

\begin{lemma}\label{lem:vc-mask}
Under the hypotheses of Lemma~\ref{lem:oscillatory}, let
$0<\delta<1$. If $\eta\log^2(2+v)\le c_\delta$ for a sufficiently
small $c_\delta>0$, there is a real $\psi$, equal to one up to
$1-\delta$ and zero from one onwards, such that
\[
                 \gamma_2\big(\psi(a(C)-z(R,C))\big)\ll_\delta 1,
           \qquad a(C)=\sum_{i\in C}a_i .
\]
\end{lemma}
\begin{proof}
On a circle of length four convolve the indicator of
$[-1,1-\delta]$ with the law of a sum of independent uniforms
starting at zero. Take $D=\lceil C_\delta(2+v)^4\rceil$ with a
sufficiently large constant, and use intervals with lengths
\[
 \delta/3,\qquad \delta/(3jH_D)\ (1\le j\le D),\qquad
                  \delta/(6j^2)\ (j\ge1).
\]
The lengths total at most $\delta$, so the sum converges and the
two constant regions are as required on $[0,2]$. Extend by constants
outside this interval. At frequency $t=\pi n/2$, the original
indicator and the first uniform give a bound
$O_\delta((1+|t|)^{-2})$ for the Fourier coefficient. Every uniform
of length $l$ has transform bounded by $\min(1,2/(|t|l))$ for
$t\ne0$. Counting lengths with $|t|l\ge4$ in the two remaining
groups gives the additional factor
\[
        O\left(\exp\{-c'_\delta\min(D,|t|/H_D)
                          -c'_\delta\sqrt{|t|}\}\right).
\]
These bounds also justify Fourier inversion at every point by
absolute convergence and continuity.

In the Fourier series evaluated at $a(C)-z$, the factor $e^{it a(C)}$
only changes the column phase. For $|t|\le D$ use \eqref{eq:slow}.
Since $H_D\ll_\delta\log(2+v)$, we may arrange
$\sqrt{2\eta}\le c'_\delta/H_D$. For $|t|>D$ use \eqref{eq:fast}.
Our choice of $D$ ensures
$C_0(v+1)\log^2(2+|t|)\le c'_\delta\sqrt{|t|}$ throughout this
range, using $\log^2(2+x)\ll x^{1/4}$ for $x\ge1$.
The sum of the costs is bounded in terms of $\delta$ alone.
\end{proof}

We prove Theorem~\ref{thm:vc} together with the next statement, which
takes account of actual residue sets as well.

\subsection{Groups with controlled overlap}
Suppose the hit set is covered by groups of tests. Write $U_g$
for the indicator of a hit in group $g$. Each group may use its
own moduli and residue sets, provided the union is unchanged.

\begin{theorem}\label{thm:cover}
Assume the tests in each group have moduli at most $Y$ and
dimension at most $v$, allowing the enlargement by $A$ in
Theorem~\ref{thm:vc} within each group. Suppose there are positive
weights $a_g$ such that, throughout a common period,
\[
               U\le h:=\sum_g a_g U_g\le K U .
\]
For $0<\gamma<\bstar/2$ and $\rho\ge C_{\gamma,A}\log^2(2+v)$,
\[
                       |p_I-p|\ll_{\gamma,A} K p e^{-\gamma\rho}.
\]
\end{theorem}

One group gives Theorem~\ref{thm:vc}. Taking one test per group
gives a bound in terms of fractional covers by congruence classes
or residue sets, without a dimension restriction. In this latter
case the estimate holds for all $\rho$, since
$p_I\le\E_I h\le(1+Y/X)\E h\le2Kp$ covers the initial range.
Unit weights allow multiplicity up to $K$ even if every prime
divisor pattern occurs.

\begin{proof}
We adapt the proof of Proposition~\ref{prop:comparison}. First
we divide the contribution of each hit among its active groups
and prove a single moment bound summed over groups. This controls
the error over a period. To control it on $I$ we will also need
a pointwise bound that uses the witnesses in those groups.

Take quotients by $h$ to be zero on misses. Let $I_{gi}$ indicate that test $i$ is the
first hit \emph{within} group $g$. Put
\[
        G_{gi}=\sqrt{a_g}\,I_{gi}/h,\qquad G_g=\sum_i G_{gi}.
\]
Then $\sum_g\sqrt{a_g}\,G_g=U$. We claim that for vectors $v_{gi}$
of norm at most one, and $V_g=\sum_i v_{gi}G_{gi}$,
\begin{equation}\label{eq:covermoment}
 \sum_g\sum_\theta d_\theta^{\beta/\log Y}
                 \|\wh V_g(\theta)\|^2\ll_\beta p
              \qquad(0<\beta<\bstar).
\end{equation}

Order the groups by independent exponential clocks of rates $a_g$,
using the same clocks at every input. Use the original order
within groups. In the direct sum over groups give each test its
label $v_{gi}$, and let $L_g$ be the $g$-component of the resulting
first-hit label. Among the active groups, $g$ wins with probability
$a_g/h$ by integration of its clock density. Thus
$\E_{\rm clocks} L_g=\sqrt{a_g}\,V_g$.

On a Boolean face of dimension $b=|J|$ in the construction of
Section~\ref{sec:encoding}, the chance that group $g$ wins at some
corner is at most $2a_g(1+b\log 2)$. Indeed this is trivial if
$a_g>1/2$. Otherwise, given that the clock rings at time $u$,
at an active corner the competing rate is $h-a_g\ge1/2$.
The union bound gives at most
$\int_0^\infty a_g\min(1,2^b e^{-u/2})\,du$.
Let $A_g$ be the event that $g$ wins somewhere on the face.
Off $A_g$ all its corner labels vanish. Thus
\[
 a_g\|D_J V_g\|^2
 =\|\E_{\rm clocks} \one_{A_g}D_J L_g\|^2
 \le\Pr(A_g)\,\E_{\rm clocks}\|D_J L_g\|^2 .
\]
Divide by $a_g$, insert the probability bound and sum to get
\[
  \sum_g \|D_J V_g\|^2\le
      2(1+b\log 2)\E_{\rm clocks}\sum_g\|D_J L_g\|^2 .
\]
Choose $\beta<\beta'<\bstar$. Each face weight
$t_j=\ell^{\beta/\log Y}-1$ grows by a factor at least
$\beta'/\beta$ on replacing $\beta$ by $\beta'$, by convexity.
This absorbs the extra linear factor uniformly in $b$. Now
the proof of Theorem~\ref{thm:moment}, applied for each clock
order at $\beta'$, gives \eqref{eq:covermoment} by the averaged
face identity. Scalar labels one give the same bound for the $G_g$.

For each group take multipliers $\mathcal S_{gi}$ as in
Proposition~\ref{prop:comparison}, with common parameters $L,T,B$
and a separate factorization $v_{gi}\cdot w_{g,d}$ in each group.
Take
\[
      W_g=\sum_i \mathcal S_{gi}G_{gi},\quad
      W=\sum_g\sqrt{a_g}\,W_g,\quad P=\Pi_L U .
\]
The Fourier coefficients of $W_g$ up to order $L$ are those of
$G_g$. On higher orders use $w_{g,d_\theta}\cdot\wh V_g(\theta)$
and \eqref{eq:covermoment}. With $R=L^{-\beta/\log Y}$ this gives
\[
    \sum_g\|W_g-G_g\|_2^2\ll_\beta B^2 pR.
\]
Every $W_g$ vanishes off its own group by \eqref{eq:constant}.
Thus $W$ is supported on hits, agrees with $P$ on low orders and
satisfies $\|W-U\|_2^2\ll_\beta K B^2pR$ by Cauchy--Schwarz
over the active groups.

For the pointwise bound define $Z_g$ at \emph{all} orders by
\[
      \wh Z_g(\theta)=w_{g,d_\theta}\wh{U_g(1-P)}(\theta).
\]
On a hit of test $i$ in group $g$,
\[
      v_{gi}\cdot Z_g=\mathcal S_{gi}\big(U_g(1-P)\big)
                =\mathcal S_{gi}(1-P)=1-P .
\]
The middle equality uses the vanishing of the difference on the
whole witnessing class. On a hit, each active group therefore
satisfies $\|Z_g\|^2\ge(1-P)^2$. Their weights sum to $h\ge1$.
For the periodic mean we use the other inequality $h\le KU$ and
$U(1-P)^2\le(U-P)^2$. Thus
\begin{align*}
 |U-W|^2&\le 2(W-P)^2+2\sum_g a_g\|Z_g\|^2,\\
 \sum_g a_g\|Z_g\|_2^2&\le B^2\E h(1-P)^2
                    \ll_\beta K B^2pR .
\end{align*}
Since $W$ and $U$ agree up to order $L$, we have
$\|W-P\|_2^2\le\|W-U\|_2^2$. Thus the right side of the pointwise
bound has mean $O_\beta(KB^2pR)$ over a period. Apply
Lemma~\ref{lem:spacing} to $W-P$ and each $Z_g$ as in
\eqref{eq:local}. Using $UW=W$ in \eqref{eq:center} now gives
\[
          |p_I-p|\ll_\beta DpF+(1+D)K B^2pR,\qquad D=T^2/X .
\]

Finally choose $\beta<\bstar$, $0<u<1/2$ and $0<\delta<1$
with $\beta u(1-\delta)>\gamma$. Take $Q=X^u$, $L=Q^{1-\delta}$,
$T=Y^A Q$, enlarging the period to contain all $b_i$.
Use Lemma~\ref{lem:vc-mask} within each group with rows $J_{b_i}$,
columns $J_d$ for $d\le T$ and weights $\log\ell/\log Q$.
The row bound is $\eta=A/(u\rho)$ and the column bound is
$1+\eta\le2$ under our threshold. This yields $B\ll_\delta1$
after rescaling. Attach zero columns above $T$. The multiplier is
$\psi(\log(d/\gcd(b_i,d))/\log Q)$, so respects
\eqref{eq:constant} since each original class is a union of
enlarged classes. We have $R\le e^{-\gamma\rho}$ and
$D=Y^{2A-(1-2u)\rho}\le e^{-\gamma\rho}$ once $Y$ and $\rho$
are sufficiently large. For bounded $Y$ use the common period
of the original tests. This proves both theorems.
\end{proof}

\subsection{A limitation of class-preserving multipliers}\label{sec:obstruction}
It is natural to try harder to smooth the cutoff and so to remove
the condition on $\rho$. There is an obstruction even if the
multiplier can see the full character and can vary with the list.

\begin{proposition}\label{prop:obstruction}
Take $n$ distinct primes in $[P,2P]$, all products of $w$ of
them as test moduli, and $Y=(2P)^w$. Work modulo the product of
all $n$ primes. Suppose each row has a Fourier multiplier which
preserves the value on every class of its modulus whenever the
input is constant on that class. Suppose the symbol vanishes on
orders above $Y^R$, and the matrix of symbols has
$\gamma_2\le B$. If this is possible for arbitrarily large $n$ at
fixed $w\ge128$, $R\ge1$, $B\ge1$, then
\[
                   1+\log B\gg w\exp(-C\sqrt R)
\]
for an absolute $C$. In particular, allowing even $B=\exp(O(R))$
requires $R\gg\log^2 w$ as $w\to\infty$.
\end{proposition}
\begin{proof}
Index each row by its $w$-set $A$ of primes. Two characters agreeing
outside $A$ agree on the zero class of this modulus. Their difference
vanishes there, so the symbols must coincide by evaluation at zero.
The symbol for the trivial character is one. Factor using row norms
at most one and column norms at most $B$. For each support $S$ average
the column vectors over all characters nontrivial exactly on $S$.
Their pairings with row $A$ depend only on $S\setminus A$ for this row.

Let $M=\lceil (R+2)w\rceil$. For $0\le l\le M$, average the
pairing over a uniform $A$ and a uniform disjoint $l$-set $S$.
Pass to a subsequence on which all these numbers converge, to
$f(l)$ say. Then $f(0)=1$ and $f(l)=0$ for $M-w\le l\le M$,
since $P^{(R+1)w}>(2P)^{Rw}$ for all sufficiently large $P$.

Write $\nabla f(m)=f(m)-f(m-1)$. We claim
\[
    H_j(m):=\sqrt{\binom wj\binom mj}\,|\nabla^j f(m)|\le B
       \quad(0\le j\le\min(w,m),\ m\le M).
\]
Generate the row using $w$ independent uniform indices, taking
the zero vector on a repetition. Do the same for the averaged
column with $m$ indices. Share the first $b$ indices of the two
lists, drawing the rest independently. The mean pairing tends to
$f(m-b)$ since accidental coincidences have probability
$O((w+m)^2/n)$. Decompose each vector function orthogonally by
subsets of its arguments, using $1-E_i$ on the subset and $E_i$
elsewhere, where $E_i$ averages one argument. Only identical
subsets of the shared positions contribute. By symmetry the
squared norms in mean of any one component of size $j$ are at
most $1/\binom wj$ and $B^2/\binom mj$ respectively. The mean
pairing is therefore $\sum_{j\le b}\binom bj c_{j,n}$, with
$|c_{j,n}|\le B/\sqrt{\binom wj\binom mj}$ independently of $b$.
Binomial inversion gives $c_{j,n}\to(-1)^j\nabla^j f(m)$,
proving the claim.

The difference recursion now propagates the zero boundary. For
$j<\min(w,m)$ it gives
\[
 H_j(m-1)\le H_j(m)+\frac{j+1}{\sqrt{(w-j)m}}H_{j+1}(m).
\]
Put $J=\lfloor w/2\rfloor$ and define
\[
  G_m=\max\left(B2^{-J},\max_{j\le\min(w,m)}2^{-j}H_j(m)\right),
                \qquad L_m=1+\log(B/G_m).
\]
At step $m$ take $b=\max(1,\lceil\log_2(B/G_m)\rceil)\le J$.
Indices $j\ge b$ contribute at most $G_m$ to $G_{m-1}$ by the
claim. At $j<b$ use the recursion, giving
\[
  G_{m-1}\le\left(1+\frac{2\sqrt2\,b}{\sqrt{wm}}\right)G_m,\qquad
  L_{m-1}\ge\left(1-\frac{2\sqrt2}{(\log 2)\sqrt{wm}}\right)L_m .
\]
Here $b\le L_m/\log 2$. The subtracted quantity is at most
$1/2$, so taking logarithms gives
$\log(L_M/L_0)\ll\sum_{m=1}^M(wm)^{-1/2}\ll\sqrt R$.
Since $L_M=1+J\log2$ and $L_0\le1+\log B$, this proves the bound.
\end{proof}

These families have dimension $w$ when $n\ge2w$. Thus the scale
of Theorem~\ref{thm:vc} is necessary for a uniform factorization
at the cost used here. The proposition does not imply that the
interval error is large. Its hypotheses demand preservation for
all inputs on all classes, whereas the sieve needs estimates for
the actual union and its witnesses together.

\section{Consequences and examples}\label{sec:apps}

\subsection{Few residues per modulus}
A small number of moduli with many prime factors need not determine
the range of the theorem. We may first discard the tests on those
moduli and pay for them directly.

\begin{corollary}\label{cor:sparse}
Let $s\ge1$ and suppose $|\Omega_q|\le s$ for every $q\le Y$.
For $0<\gamma<\bstar/2$, if
\[
 \rho\ge C_\gamma
    \bigl(1+\log(1+\log s+\log(1+\log Y))\bigr)^2,
\]
then $|F_I-F|\ll_\gamma e^{-\gamma\rho}$.
For one class per modulus and large $Y$, it suffices that
$\rho\ge C'_\gamma(1+\log\log\log Y)^2$.
\end{corollary}
\begin{proof}
Take $r=\lceil(\rho+\log s+2\log(1+\log Y))/\log 2\rceil$
and discard the tests with $\omega(q)>r$. A single class costs
at most $1/q$ over the period and at most $1/q+1/X\le2/q$
on the interval. The combined cost is at most
\[
 3s\,2^{-r}\sum_{q\le Y}\frac{\tau(q)}{q}
       \le 3s\,2^{-r}(1+\log Y)^2 \le 3 e^{-\rho},
\]
since $2^{\omega(q)}\le\tau(q)=\sum_{d\mid q}1$ and one may
sum over $q=ab$. For the retained moduli we have
\[
 H_r\ll 1+\log(1+\log s+\log(1+\log Y))+\log(1+\rho).
\]
Since $\log^2(1+\rho)=o(\rho)$, taking the constant in the
hypothesis sufficiently large ensures the condition in
Theorem~\ref{thm:main}. Apply that theorem with $p\le1$ and
add the discarded cost.
\end{proof}

\subsection{Weighted tests}
\begin{corollary}\label{cor:weights}
Let $W_i$ be a finite list of functions from $\Z$ to $[0,1]$
with periods $q_i\le Y$. Put $V=\prod_i W_i$.
Under the conditions of Theorem~\ref{thm:main} on the $q_i$,
\[
 |\E_I V-\E V|\le C_\gamma(1-\E V)e^{-\gamma\rho}.
\]
In particular this applies to $t^N$ for $0\le t\le1$, where
$N$ counts hits with multiplicity and $0^0=1$.
\end{corollary}
\begin{proof}
Choose independent uniform $u_i$ in $[0,1]$. Test $i$ forbids the
residues where $W_i(n)<u_i$. The probability of surviving all tests
at $n$ is $V(n)$. Average \eqref{eq:main} over the $u_i$, including
the factor $p$, whose average is $1-\E V$. For $t^N$ take $W_i$
equal to $t$ on a hit of test $i$ and one elsewhere.
\end{proof}

\subsection{A graph on primes}
Let $G$ be any simple graph on a finite set $\mathcal P$ of primes
at most $\sqrt Y$. We count integers for which no edge $\{p,r\}$
has both endpoints dividing the integer. For each edge we forbid
$n\equiv0\pmod{pr}$. Thus $n$ survives exactly when the vertices
dividing $n$ form an independent set in $G$. A vertex may belong
to arbitrarily many edges. Since $\omega(pr)=2$, for any fixed
$0<\gamma<\beta_2/2$ the proportion of such integers in $I$ is
\[
 \prod_{p\in\mathcal P}(1-1/p)
   \sum_{\substack{S\subseteq\mathcal P\\ S\ \mathrm{independent\ in}\ G}}
       \ \prod_{p\in S}\frac{1}{p-1}
       +O_\gamma(e^{-\gamma\rho}).
\]
This follows for large $\rho$ by Corollary~\ref{cor:rank}, and
for bounded $\rho$ by increasing the implied constant.
Indeed the prime divisibility events are independent over a period
of length $\prod_{p\in\mathcal P}p$. The probability that
$\{p\in\mathcal P:p\mid n\}=S$ is
\[
 \prod_{p\in S}\frac1p\prod_{p\in\mathcal P\setminus S}(1-1/p)
 =\prod_{p\in\mathcal P}(1-1/p)\prod_{p\in S}\frac1{p-1}.
\]
Summing over the independent sets gives the periodic density. If
there are no edges, the sum in the interval formula factors as
$\prod_{p\in\mathcal P}(1+1/(p-1))$, cancelling the prefactor.
The error is uniform in the graph.

\section{Sharpness of the range}\label{sec:sharpness}

Allow the residues $\{0,1,4\}$ modulo $7$ and $\{0,3,6,7,10\}$
modulo $11$, with no other restrictions. The periodic density is
$15/77$. Of the $30$ integers from $7$ through $36$, eleven survive.
Of the $30$ from $44$ through $73$, only $50$ survives. The two lists
have a simple origin. Starting at zero, take the first three multiples
of $11$ modulo $7$ and the first five multiples of $7$ modulo $11$.
The survivors are precisely $n\equiv11j+7\ell\pmod{77}$ with
$0\le j<3$ and $0\le\ell<5$. At frequency $1/77$ the phase
$n/77$ therefore splits as $j/7+\ell/11$ modulo one.

This splitting lets us build a large Fourier coefficient one
modulus at a time. Averaging over an interval of length at most
half the period retains a fixed fraction of its magnitude. As
the interval moves, the error has mean zero, so this coefficient
forces deviations of both signs.

\subsection{One large Fourier coefficient}
\begin{proposition}\label{prop:one-frequency}
Let $q_1,\ldots,q_k$ be pairwise coprime integers in $[2,Y]$ with
$M=\prod_i q_i\ge2X$. There is a single system using these moduli
and two intervals $I_+,I_-$ of length $X$ such that
\begin{equation}\label{eq:both-signs}
       F_{I_+}-F\ge\frac{2}{\pi^{k+1}},
       \qquad F-F_{I_-}\ge\frac{2}{\pi^{k+1}}.
\end{equation}
\end{proposition}

\begin{proof}
Put $L_i=M/q_i$ and $h_i=\lfloor q_i/2\rfloor$. Allow exactly
the residues $L_i j\bmod q_i$ with $0\le j<h_i$. Every integer
modulo $M$ has a unique representation
\[
 n\equiv\sum_{i=1}^k L_i j_i\pmod M,\qquad 0\le j_i<q_i.
\]
Indeed, reduction modulo $q_i$ removes the other terms and $L_i$
is invertible there. Thus $n$ survives precisely when every $j_i<h_i$.
Since $n/M\equiv\sum_i j_i/q_i\pmod1$, we obtain
\begin{align*}
 |\wh f(1/M)|
 &=\prod_{i=1}^k\left|\frac1{q_i}
               \sum_{j=0}^{h_i-1}\ee(-j/q_i)\right|\\
 &=\prod_{i=1}^k\frac{\sin(\pi h_i/q_i)}{q_i\sin(\pi/q_i)}
 \ \ge\ \pi^{-k}.
\end{align*}
For even $q_i$ the numerator is one. When $q_i$ is odd, the
double-angle formula gives the ratio $1/(2q_i\sin(\pi/(2q_i)))$. In either case
$\sin t\le t$ for $t\ge0$ gives the lower bound.

Now view the error as a function of the left endpoint,
\[
 G(a)=\frac1X\sum_{r=0}^{X-1}f(a+r)-F.
\]
It has mean zero over $a\bmod M$. At frequency $1/M$, translation
by $r$ multiplies the coefficient of $f$ by $\ee(r/M)$. Hence
\[
 |\wh G(1/M)|=|\wh f(1/M)|\,
       \frac{\sin(\pi X/M)}{X\sin(\pi/M)}
       \ge \pi^{-k}\frac{2}{\pi},
\]
using $\sin t\ge2t/\pi$ for $0\le t\le\pi/2$ in the numerator.

For both signs, observe that the two functions
$G-\min G$ and $\max G-G$ are nonnegative. Each has the same
first Fourier magnitude as $G$. This magnitude is bounded by the
mean of either function, giving \eqref{eq:both-signs}.
\end{proof}

We can also keep the periodic density bounded away from zero.
Suppose the $q_i$ are odd and $2q_i\le Y$. Use tests modulo $2q_i$
that allow all odd integers and apply the original exclusions on even
integers. As each residue modulo $M$ occurs with both parities in
a period of length $2M$, the new density is
$(1+F)/2\in[1/2,3/4]$, where $F=\prod_i h_i/q_i$. At frequency
$1/M$ the odd integers contribute zero and the even integers
contribute $\wh f(1/M)/2$. The same interval argument gives both
signs with lower bound $1/\pi^{k+1}$.

\subsection{Choosing the moduli}
For $\tfrac32\log X\le Y\le X$ and sufficiently large $X$, put
\[
 k=\left\lceil\frac{\log(2X)}{\log(Y/256)}\right\rceil.
\]
We claim that there are $k$ distinct primes in $(Y/256,Y]$.
Their product exceeds $2X$, so Proposition~\ref{prop:one-frequency}
will give
\begin{equation}\label{eq:prime-lower}
              \Delta(X,Y)\ge\Delta_{\rm pr}(X,Y)\ge 2\pi^{-(k+1)}.
\end{equation}

Here is an elementary verification. Put
$\vartheta(y)=\sum_{p\le y}\log p$, summed over primes.
The least common multiple bound from Section~\ref{sec:intro}
gives $\sum_{p^a\le y,\ a\ge1}\log p\ge y\log2-O(\log y)$.
Terms with $a\ge2$ contribute at most $\sqrt y\log y$, since each
$p\le\sqrt y$ contributes at most $\log y$. For the other direction,
every prime in $(n,2n]$ divides $\binom{2n}{n}\le4^n$. Taking
$n=\lceil y/2\rceil$ gives
$\vartheta(y)-\vartheta(y/2)\le y\log2+O(\log y)$ for $y\ge2$.
Summing over dyadic intervals gives
$\vartheta(y)\le 2y\log2+O(\log^2 y)$.
Thus
\[
 \vartheta(Y)-\vartheta(Y/256)\ge
 \big((1-2/256)\log 2-o(1)\big)Y\ge0.68Y .
\]
On the other hand $k\log Y\le(1+O(1/\log Y))\log(2X)+\log Y
\le(2/3+o(1))Y$. Since each prime in $(Y/256,Y]$ contributes at most $\log Y$
to the difference of the two $\vartheta$ values, there are at
least $k$ such primes. We will use
\[
    k=\rho+O\left(1+\frac{\rho}{\log Y}\right).
\]
For the variant with density in $[1/2,3/4]$, use $Y/2$ in
place of $Y$ throughout. This works for $Y\ge 3\log X$.
The numerical factor $3/2$ is convenient for the elementary proof.
With the prime number theorem one may use $Y\ge(1+\epsilon)\log X$
for any fixed $\epsilon>0$, by taking primes from $(bY,Y]$ with
$0<b<\epsilon/(1+\epsilon)$ and replacing $Y/256$ by $bY$.

\begin{proof}[Proof of Theorem~\ref{thm:range}]
If $\log Y=o(\sqrt{\log X})$, Corollary~\ref{thm:uniform} applies
eventually for each fixed $A>0$. In the other direction, whenever
$\log Y\ge c\sqrt{\log X}$ for a fixed $c>0$, we have
\[
 k=\rho+O\left(1+\frac{\log X}{(\log Y)^2}\right)=\rho+O_c(1).
\]
Since $\rho\le (\log Y)/c^2$, \eqref{eq:prime-lower} gives
\begin{equation}\label{eq:power-obstruction}
 \Delta(X,Y)\gg_c \exp(-(\log\pi)\rho)
                       \ge Y^{-(\log\pi)/c^2}.
\end{equation}
If this range occurs along a subsequence, the estimate
$\Delta(X,Y)\ll_A Y^{-A}$ fails there for every $A>(\log\pi)/c^2$.
This proves the equivalence. If
$\log Y/\sqrt{\log X}\to\infty$, then $\rho=o(\log Y)$, giving
$Y^A\Delta(X,Y)\to\infty$ for every fixed $A>0$.

For $Y=X^\delta$ we can take $k=\lfloor1/\delta\rfloor+1$,
since then $(Y/256)^k>2X$ for large $X$. The lower bound in
\eqref{eq:prime-lower} is now a positive constant. All the lower
bounds in this proof use only prime moduli.

For fixed $r$, Theorem~\ref{thm:main} gives $\Delta_r=o(1)$ if
$\rho\to\infty$. Otherwise $Y\ge X^\delta$ along a subsequence
for some fixed $\delta>0$. Monotonicity in $Y$ and the prime
construction give a positive lower bound on this subsequence.
\end{proof}

\subsection{Size of the error}
On the boundary $Y=\exp(c\sqrt{\log X})$,
\eqref{eq:power-obstruction} rules out a uniform $O(Y^{-A})$
bound when $c>\sqrt{(\log\pi)/A}$. Corollary~\ref{thm:uniform}
gives it for $c<\sqrt{\bstar/(2A)}$. The best constant remains open.

\begin{corollary}\label{cor:rate}
For sufficiently large $X$ and $\tfrac32\log X\le Y\le X$, there are
absolute constants $c_1,c_2>0$ such that
\[
       e^{-c_2\rho}\ll\Delta_{\rm pr}(X,Y)\le\Delta_r(X,Y)
                   \ll_r e^{-c_1\rho}
\]
for each fixed $r\ge1$. Under \eqref{eq:general} with
$\gamma=0.148$ the same bounds hold for $\Delta(X,Y)$
with absolute implied constants.
\end{corollary}
\begin{proof}
For the prime lower bound use \eqref{eq:prime-lower} and
$k=O(\rho)$, uniformly for $Y\ge\tfrac32\log X$. The upper bound follows
from Theorem~\ref{thm:main} with $c_1=0.148$. For fixed $r$ and
$\rho<C_\gamma H_r^2$ we use $\Delta_r\le1$, increasing the
implied constant by a factor depending only on $r$.
\end{proof}

For unrestricted moduli, is $\rho\to\infty$ alone sufficient
for $\Delta(X,Y)=o(1)$? The argument here needs
\eqref{eq:general} to bound the norms in \eqref{eq:factor}.

\section{A reduction to a single fixed power}\label{sec:amplification}

For every fixed $0<\delta\le1$ the prime examples keep
$\Delta(X,X^\delta)$ bounded away from zero. Could it approach
one along a subsequence? Ruling this out for even one such $\delta$
would settle the vanishing question for all $Y=X^{o(1)}$.

\begin{theorem}\label{thm:equivalent}
The following assertions are equivalent for unrestricted systems.
\begin{enumerate}
\item For every sequence with $\rho\to\infty$ we have
      $\Delta(X,Y)\to0$.
\item For some fixed $R\ge1$ we have
      $\limsup_{X\to\infty}\Delta(X,X^{1/R})<1$.
\item Uniformly in the system and the interval, for all sufficiently
      large $\rho$ we have $|p_I-p|\ll p/\rho$.
\end{enumerate}
\end{theorem}

The last assertion concerns relative error, even for an arbitrarily
rare hit. None of the three assertions is established here.
The proof uses the freedom to take an unlimited union at no cost
in the modulus bound. Taking an intersection of $m$ hits costs a
factor $m$ in its logarithm.

\subsection{A random union}
For $t>0$ and a positive integer $m$ put
\[
                  H_{m,t}(x)=\frac{x^m}{t^m+x^m}.
\]
Suppose a random translated copy of a system with moduli at most
$Y$ hits a fixed integer $n$ with probability $x$. Make a trial
by intersecting $m$ independent copies, so the probability is
$x^m$. Take the union of $K$ independent trials, where independently
$\Pr(K=j)=(1-a)a^j$ for $j\ge0$, $a=1/(1+t^m)$. The probability
of a miss is
\[
           \sum_{j\ge0}(1-a)a^j(1-x^m)^j=1-H_{m,t}(x).
\]
Every realization is a finite union of classes of moduli at most
$Y^m$. Indeed, distribute the intersections over the unions.
A compatible intersection is a class modulo the least common
multiple. The new system has the original common period.

For $0\le x\le1$ and $0<t\le1$ the probability of being on the
wrong side of the threshold is at most
\begin{equation}\label{eq:gate}
 \left|H_{m,t}(x)-\one_{\{x\ge t\}}\right|
                          \le e^{-m|x-t|}.
\end{equation}
For $0<x<t$ use $(x/t)^m$, and for $x\ge t$ use $(t/x)^m$.
The logarithm has derivative at least one on $(0,1]$.
This estimate has a transition of width $1/m$.

\subsection{From local oscillation to almost total disagreement}
Let $p_+,p_-$ be the maximum and minimum hit proportions of a
fixed system over intervals of length $X$. For a nonempty union put
$d=(p_+-p_-)/p_+$. As $p$ is the average of these window proportions,
$p_+\ge p\ge1/Y$.

\begin{proposition}\label{prop:amplify}
Let $N=\lfloor X^{1/3}\rfloor$. For $1\le m\le\rho/3$ integral
and $Y^m\le N$ we have, with absolute constants,
\begin{equation}\label{eq:amplify}
                 1-\Delta(N,Y^m)\ll \exp(-md/64).
\end{equation}
\end{proposition}
\begin{proof}
Write $L=\lfloor X^{2/3}\rfloor$. We may suppose $md>1$ and
$d>128YX^{-1/3}$. Otherwise $md$ is bounded since
$\rho Y^{1-\rho/3}$ is bounded for $\rho\ge3$. We can likewise
take $\rho$ sufficiently large.

We use the random union twice. The first use converts the
relative oscillation $d$ into an absolute gap on a shorter
interval, keeping the modulus bound $Y$. We fix a system with
this gap. The second use spends the larger modulus bound $Y^m$
to move the two proportions close to opposite ends of $[0,1]$.

First use the function $H_{1,p_+}$ with shifts uniform in
$\{0,\ldots,X-1\}$.
The input probability as a function of $n$ is the proportion
in the length-$X$ window starting at $n$. It moves by at most
$1/X$ per step. On the two length-$L$ intervals beginning at
maximizing and minimizing starts, the expected hit proportions
therefore differ by at least
\[
 H_{1,p_+}(p_+)-H_{1,p_+}(p_-)-2YL/X
   \ge d/4-2YX^{-1/3}\ge d/8 ,
\]
since $H_{1,p_+}$ has derivative at most $1/p_+$. Fix a realization
with at least this signed difference. Its hit indicator $V$ still
uses moduli at most $Y$. On one length-$L$ interval its mean $b_0$
differs from its periodic mean $b_*$ by at least $d/16$.

For the second randomization put
\[
                b(n)=\frac1L\sum_{h=0}^{L-1} V(n+h).
\]
On the first $N$ starts of the chosen interval we have
$|b(n)-b_0|\le N/L\le d/64$. Over a full period,
\begin{equation}\label{eq:windowvariance}
             \E |b-b_*|^2\ll e^{-\rho/8}.
\end{equation}
Indeed a nonconstant character of order $D$ has average of modulus
at most $\min(1,D/L)$ by complete periods and a remainder. The
square of this bound is at most $(D/L)^{1/(4\log Y)}$.
Apply Parseval and Theorem~\ref{thm:moment} with $\beta=1/4$,
using $L\ge\sqrt X$. By Chebyshev's inequality the proportion
of the period with $|b(n)-b_*|>d/64$ is
$\ll d^{-2}e^{-\rho/8}\le m^2 e^{-\rho/8}$, since $md>1$.

Now use $m$ as in the proposition, $t=(b_0+b_*)/2$, and shifts
uniform in $\{0,\ldots,L-1\}$. The expected indicator is
$H_{m,t}(b(n))$. Except on the indicated exceptional set for the
periodic mean, the two input probabilities are on opposite sides
of $t$, each at distance at least $d/64$. By \eqref{eq:gate}
the expected difference of the two means, taken with the sign of
$b_0-b_*$, is at least
\[
              1-2e^{-md/64}-O(m^2 e^{-\rho/8}).
\]
Each realization contributes at most $\Delta(N,Y^m)$.
Since $m\le\rho/3$ and $d\le1$, this proves \eqref{eq:amplify}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:equivalent}]
If the second assertion fails, take increasing $X_j$ with
$X_j^{1/j}\ge2$ and $\Delta(X_j,X_j^{1/j})>1-1/j$.
This contradicts the first assertion. Assume the second and
take $m=\lfloor\rho/(4R)\rfloor$ in Proposition~\ref{prop:amplify}.
For sufficiently large $\rho$ we have $Y^m\le X^{1/(4R)}\le N^{1/R}$.
By the second assertion there is an $\epsilon>0$ such that, for
all sufficiently large $N$,
\[
 \epsilon\le 1-\Delta(N,N^{1/R})\le 1-\Delta(N,Y^m)
                      \ll e^{-md/64}.
\]
Thus $md\ll1$ and $d\ll1/\rho$. Both $p_I$ and $p$ lie between
$p_-=(1-d)p_+$ and $p_+$. For sufficiently large $\rho$ this gives
\[
 \frac{|p_I-p|}{p}\le\frac{p_+-p_-}{p_-}
                  =\frac{d}{1-d}\ll\frac1\rho .
\]
The empty case is exact. The third assertion implies the first
since $p\le1$.
\end{proof}

In particular, a counterexample would give much more than a
nonvanishing discrepancy. Starting from an absolute gap bounded
below and taking $m=\lfloor\sqrt\rho\rfloor$ produces examples
still in the subpower range, now with one of the two hit
proportions exponentially small in $\sqrt\rho$ and the other
exponentially close to one.

\section*{Verification and AI assistance}
The accompanying Lean~4 development proves the interval comparison
(Theorem~\ref{thm:main}), the fixed-power and fixed-rank estimates
(Corollaries~\ref{thm:uniform} and~\ref{cor:rank}) and the range
theorem (Theorem~\ref{thm:range}). It includes the restriction count,
the additive shifts, the smooth cutoff, the interval comparison for
arbitrary integer starts and positive common periods, and the prime
construction using one frequency. It also proves the equivalences
in Theorem~\ref{thm:equivalent}, including quantitative amplification
for sufficiently large $\rho$.

The proofs in Sections~\ref{sec:families} and~\ref{sec:apps} are
in prose, as are the alternative digit-tree argument, the endpoint
example for vector labels and the parity variant of the lower bound.

ChatGPT and Codex (OpenAI) contributed to the mathematical arguments,
the exposition, the computational checks and the Lean formalization.
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}